\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\vp}{v_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Iwasawa measures and second solutions of Apéry type},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Iwasawa measures and companion solutions]{Iwasawa measures and second solutions of Apéry type}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
For each of Zagier's six sporadic second-order recurrences, we construct measures on $\Zp^\times$ whose total mass is a normalized coefficient of the second solution. At index $mp^s$ with $1\le m<p$, the measures at successive heights agree modulo $p^{2s}$. In the Franel case the total masses even agree modulo $p^{3s}$, although this gain in precision can disappear on individual residue classes. We use the limiting measures to deform the elliptic period defect in the weight variable and distinguish the intrinsic first digit from the higher digits that depend on the choice of lift.
\end{abstract}
\maketitle
\section{Results and conventions}
Fix a prime $p\ge5$. We normalize $\vp(p)=1$ and $\vp(0)=+\infty$. Let $\psi=\chi_{-3}$, $\eta=\psi(p)$ and
\[
\begin{array}{c|rrr|c}
r&a_r&b_r&c_r&\chi_r\\\hline
0&10&3&9&\eta\\
4&7&2&-8&1\\
36&-17&-6&72&\eta
\end{array}
\]
Write $U_{r,0}=1$, $U_{r,1}=b_r$, $W_{r,0}=0$, $W_{r,1}=1$. Both sequences satisfy, for $n\ge2$,
\[
 n^2 V_n=(a_rn(n-1)+b_r)V_{n-1}-c_r(n-1)^2V_{n-2}.\tag{1}
\]
Thus $U_{4,n}=\sum_{k=0}^n\binom nk^3$. We call $W_r$ the companion solution. Its generating series satisfies an inhomogeneous equation. In the classification of \cite{PG08}, $r=0,4,36$ correspond to C, A, F. We reserve the letters B, D, E for the other three rows.

\begin{thm}\label{main}
Let $m\ge1$, $s\ge0$, $\ell=\lfloor\log_p m\rfloor$ and
\[
 R_{r,s,m}=\chi_r^{-s}p^{2s}W_{r,mp^s}.
\]
Then $p^{2\ell}R_{r,s,m}\in\Zp$ and for $s\ge1$
\[
 \vp(R_{r,s,m}-R_{r,s-1,m})\ge
 \begin{cases}2s-2\ell & r=0,36,\\ 3s-2\ell &r=4.\end{cases}
\]
\end{thm}

\markbox{\textbf{Application.} For $m<p$ the limit exists, with at least $2s+2$ correct digits at height $s$. The same precision holds for an entire series in the weight variable. For two fixed orbits we compute two digits of an exceptional weight. Interpolation recovers the original defect modulo $p$, and we specify its higher digits explicitly.}

\section{Coefficient extraction at level six}
We use Zagier's modular parametrization \cite{zag,beu}. We give the details of the extraction because the index $N$ need no longer be prime. For $j\ge1$ define
\[
 A_j=\sum_{d\mid j}\psi(j/d)d^2,\quad B_j=\sum_{d\mid j}\psi(d)d^2,\quad
 A(q)=\sum_{j\ge1}A_jq^j,\quad B(q)=\sum_{j\ge1}B_jq^j.
\]
Write $M(q)=1-B(q)-8B(q^2)=\sum_{j\ge0}m_jq^j$ and
\[
 (g_0,g_4,g_{36})=(A(q)-8A(q^2),B(q)-B(q^2),A(q)+A(q^2)).
\]
Let $g_{r,j}=[q^j]g_r$, $z_r=g_r/M$ and $h_r=q/z_r\in1+q\mathbb Z[[q]]$. Define
\[
 K_r(N,k)=[q^k]h_r^NM,\qquad N\ge1,\quad k\ge0.
\]
\begin{lem}\label{coeff}
For every $N\ge1$ we have
\[
 U_{r,N}=K_r(N,N),\qquad
 W_{r,N}=\sum_{j=1}^N\frac{g_{r,j}}{j^2}K_r(N,N-j).\tag{2}
\]
\end{lem}
\begin{proof}
With $\eta_d$ denoting the Dedekind eta function at $d\tau$ and $q=e^{2\pi i\tau}$, row C of \cite[\S{}8.7]{beu} gives
\[
 t=\left(\frac{\eta_6^2\eta_1}{\eta_2^2\eta_3}\right)^4,\qquad
 \Theta_0=\sum_{n\ge0}U_{0,n}t^n=\frac{\eta_3\eta_2^6}{\eta_1^3\eta_6^2}.
\]
Set $z=t/(1-rt/4)$, $\Theta=\sum U_{r,n}z^n$, $f=1-a_rz+c_rz^2$ and $\delta=q\,d/dq$. By substitution into (1), $\Theta=(1-rt/4)\Theta_0$. The modular coordinate identity in \cite[\S{}4]{PG08}, transformed by $t\mapsto z$, gives $\delta z/z=f\Theta^2$. Thus $\Theta\,\delta z/z=(1-t)(1-9t)\Theta_0^3$.

This last form and its product with $z$ are holomorphic of weight three and character $\psi$ for $\Gamma_0(6)$. Indeed, $t$ is a global parameter with a simple pole at the cusp $1/2$, where $\Theta_0$ has a simple zero by the formula for the orders of eta quotients. The factors $1-t$ or $1-9t$ cancel the other possible poles. The series $A$ and $B-1/9$ are Eisenstein series of level three. The Sturm bound is three. Comparing $1-q-5q^2-q^3$ and $q+(-5,-4,4)_r q^2+(9,1,9)_r q^3$ identifies the two forms with $M,g_r$. Hence $z=z_r$.

Let $\theta=z\,d/dz$ and $w=\sum W_{r,n}z^n$. The operator $\theta f\theta-b_rz+c_rz^2$ annihilates $\Theta$ and maps $w$ to $z$. Variation of parameters gives $\delta^2(w/\Theta)=zM=g_r$. Since $w(0)=0$, we obtain $w/\Theta=\sum_{j\ge1}g_{r,j} q^j/j^2$. For the coefficient of index $N$ we take the residue of $wz^{-N}dz/z$ at $q=0$. Substituting $\Theta\,dz/z=M\,dq/q$ gives (2). The same calculation with $\Theta$ yields the diagonal.
\end{proof}

\section{From the diagonal to all coefficients}
The key step is to recover information about $h^N M$ from its diagonal. We suppress $r$ in this section.

\begin{lem}\label{transfer}
Let $h\in 1+q\Zp[[q]]$, $M=\sum m_jq^j\in\Zp[[q]]$ and $K(N,k)=[q^k]h^NM$. Suppose that for every $n>0$ divisible by $p$, with $a=\vp(n)$,
\[
 m_n-m_{n/p}\equiv K(n,n)-K(n/p,n/p)\equiv0\pmod{p^{2a}}.
\]
Then for $p\mid N$, $p\mid k$ and $b=\min(\vp(N),\vp(k))$,
\[
 K(N,k)-K(N/p,k/p)\equiv0\pmod{p^{2b}}.\tag{3}
\]
\end{lem}
\begin{proof}
The case $k=0$ is immediate. Let $a=\vp(N)$,
\[
 D=p^{-1}\log\!\left(\frac{h(q)^p}{h(q^p)}\right)\in q\Zp[[q]],\qquad L=MD .
\]
Integrality follows from the Frobenius endomorphism modulo $p$. Since $h(q)^N=h(q^p)^{N/p}\exp(ND)$, the terms of degree at least two in $D$ are divisible by $p^{2a}$, because $ia-\vp(i!)\ge2a$ for $i\ge2$, $a\ge1$ and $p\ge5$. Let $J=h(q^p)^{N/p}$ and
\[
 C=\sum_{j\ge1}\frac{[q^j](M(q)-M(q^p))}{j}q^j,\qquad
 L_*=L-C(\delta h/h)(q^p).
\]
The hypothesis on $M$ gives $\vp([q^j]C)\ge\vp(j)$. The identity $\delta J=NJ(\delta h/h)(q^p)$ gives $\vp([q^u]J)\ge\max(0,a-\vp(u))$ for $u>0$. Integrating the term $J\delta C$ by parts, we find that the difference in (3) is congruent modulo $p^{2a}$ to
\[
 [q^k](J\delta C+NJL)=k[q^k]JC+N[q^k]JL_*.\tag{4}
\]
The first summand is zero modulo $p^{2b}$. Indeed, if the index $j$ of $C$ has valuation less than $b$, then $\vp(k-j)=\vp(j)$ and $J$ supplies the missing divisibility.

We prove by induction on $k\ge1$ that $\vp([q^k]L_*)\ge\vp(k)$. For $p\nmid k$ integrality suffices. Otherwise take $N=k$ in (4). The diagonal hypothesis gives $[q^k]JL_*\equiv0\bmod p^a$. For each $0<j<k$, induction and the same estimate used for $C$ show that $[q^j]L_*\,[q^{k-j}]J$ is a multiple of $p^a$. Since $J(0)=1$ and $L_*(0)=0$, this proves the induction step. Applying the estimate to $L_*$ in (4) for arbitrary $N,k$ now proves (3).
\end{proof}

In our case the diagonal hypothesis is Theorem 1.1 of Straub \cite{str} for rows C, A and F. In F the factor $(-1)^n$ is unchanged on removing $p$. The hypothesis on $M$ is verified directly in (5).

\section{A measure for each companion solution}
Let $Q_a=\sum_{i=0}^a(\eta p^2)^i$. By the divisor sums of \S{}2, if $p\nmid j$,
\[
 m_{p^a j}=Q_a m_j,\qquad g_{r,p^a j}=\chi_r^a Q_a g_{r,j}.\tag{5}
\]
This verifies the remaining hypothesis of Lemma \ref{transfer}. We write $[u]$ for the Dirac mass at $u\in\Zp^\times$ and $j^\circ=j/p^{\vp(j)}$ for the unit part. For $N=mp^s$ set
\[
 \nu_{r,s,m}=\chi_r^{-s}p^{2s}
 \sum_{j=1}^N\frac{g_{r,j}}{j^2}K_r(N,N-j)[j^\circ].\tag{6}
\]
The total mass is $R_{r,s,m}$ by (2). A congruence of measures means that every compact open set receives congruent masses. We identify $\Zp[[\Zp^\times]]$ with the inverse limit of the group rings of $(\mathbb Z/p^a\mathbb Z)^\times$. For a measure with bounded denominators we work in this ring after inverting $p$.
\begin{thm}\label{measure}
The measures $p^{2\ell}\nu_{r,s,m}$ are integral and for $s\ge1$
\[
 \nu_{r,s,m}-\nu_{r,s-1,m}\in p^{2s-2\ell}\Zp[[\Zp^\times]] .
\]
The limit $\nu_{r,\infty,m}$ is a convergent sum of point masses.
\end{thm}
\begin{proof}
We always have $\vp(j)\le s+\ell$, which gives integrality. The terms with $p\nmid j$ already contribute $p^{2s}$. For $j=pk$ we pair the mass of $j^\circ$ with that of $k^\circ$ at the preceding level. Apart from the factor $\chi_r^{-s}p^{2s-2}/k^2$, this leaves
\[
 g_{r,pk}K_r(N,N-pk)-\chi_r g_{r,k}K_r(N/p,N/p-k).
\]
By (5) the difference of the signed $g$ factors has valuation at least $2+2\vp(k)$. The difference of the two $K$ factors has valuation at least $2\min(s,1+\vp(k))$ by (3). Since $\vp(k)\le s-1+\ell$, the bound holds even before grouping the masses. The finite sums form a Cauchy sequence in the supremum norm on their pointwise coefficients. Only finitely many coefficients of the limit lie outside each $p^a\Zp$, so the sum converges.
\end{proof}

\textbf{Formula for a single atom.} Write $K_r^\infty(A,B)=\lim_{v\to\infty}K_r(p^v A,p^v B)$, which exists by (3). If $p\nmid j$, the coefficient of $[j]$ in the limiting sum is
\[
 \frac{g_{r,j}}{j^2(1-\eta p^2)}
 \sum_{\substack{t\ge-\ell\\mp^t\ge j}}
 \chi_r^{-t}p^{2t} K_r^\infty(mp^t,mp^t-j)
  \qquad(m\ge1).
\]
In (6) the indices contributing to this atom are $jp^{s-t}$ with $-\ell\le t\le s$ and $mp^t\ge j$. If $t<0$, the condition $mp^t\ge j$ does not imply that $mp^t$ is an integer. To avoid this restriction we define $K_r^\infty(A,B)$ in this case for rational arguments whose denominators are powers of $p$, starting the limit at a value of $v$ large enough for both indices to be integers. The same estimate (3) proves convergence. By (5) we obtain the factor $Q_{s-t}$, which tends to $(1-\eta p^2)^{-1}$. The factor $p^{2t}$ bounds the tail uniformly and justifies passage to the limit.

\textbf{The precision can be sharp.} For $p=5$, $m=1$, $r=4$ and $s=1$ the mass of the class $4\bmod5$ is $5^2g_{4,4}K_4(5,1)/16$. Here $g_{4,4}=16$ and $K_4(5,1)\equiv-1\bmod5$. The class was empty at height zero. The exponent three in Theorem \ref{main} for Franel numbers requires cancellation among classes.

\subsection{The same descent for Zagier's other three rows}
\begin{cor}
Theorems \ref{main} (bound $2s-2\ell$) and \ref{measure} extend to B, D and E with the following conventions. The columns give the parameters in (1) and the sign replacing $\chi_r$.
\[
 \begin{array}{c|c|c}
 {\rm B}&(9,3,27)&(\frac{-3}p)\\
 {\rm D}&(11,3,-1)&1\\
 {\rm E}&(12,4,32)&(\frac{-1}p)
 \end{array}
\]
\end{cor}
\begin{proof}
For B we normalize the modular parameter to $t=q+O(q^2)$ using the alternating-sign row, with $(-a,-b,c)$, $U'_n=(-1)^n U_n$ and $W'_n=(-1)^{n-1}W_n$. The factor $(-1)^{m-1}$ that recovers the masses of B is constant in $s$. No change is needed in D or E. We use the parametrizations of \cite[\S\S{}8.6, 8.8 and 8.9]{beu}. In each case $M=(1-at+ct^2)\Theta^3$, $g=tM$, $h=q/t$ with the normalized parameters. The proof of (2) by residues is identical. The diagonal hypothesis is \cite[Theorem 1.1]{str}.

In this proof $A_j(q),B_j(q)$ denote the two series of \S{}2 for the odd character of conductor $j=3,4$. In B and E we have
\[
 \begin{array}{c|cc}
 &M&g\\\hline
 {\rm B}&1-9 B_3(q^3)& A_3(q)\\
 {\rm E}&1-4 B_4(q^2)& A_4(q)-8A_4(q^2).
 \end{array}
\]
In D, let $\rho$ be the character modulo five with $\rho(2)=i$. Let $T$ be the Eisenstein series with constant term $-(2+i)/5$ and coefficients $\sum_{d\mid n}\rho(d)d^2$. Then
\[
 M=2\operatorname{Re}((-1+i/2)T),\qquad g=2\operatorname{Re}((1/2+i)T).
\]
The real part is taken coefficientwise. The valence formula verifies these identities. The forms $M,g$ are holomorphic of weight three because $\Theta$ has a simple zero at the simple pole of $t$. The groups are $\Gamma_0(9)$, $\Gamma_1(5)$ and $\Gamma_0(8)$ in the order B, D, E. In D we restrict the forms of character $\rho,\bar\rho$ to $\Gamma_1(5)$ before combining them. All three groups have projective index twelve. It suffices to compare coefficients through degree three. The triples for $M$ are $(0,0,-9),(-2,-6,7),(0,-4,0)$ in the order B, D, E. For $g$ they are $(1,3,9),(1,-7,19),(1,-4,8)$.

Thus $m_{pj}-m_j$ and $g_{pj}-\chi_r g_j$ are divisible by $p^{2+2\vp(j)}$. In D, separating the divisors gives the factor $\rho(p)^a p^{2a}$ in the difference at height $a$. For $p=5$ the difference vanishes. These two bounds are all we use from (5) in the proof of convergence of the measures.
\end{proof}

For $m=1$ the limiting masses agree modulo $p^3$ with those at height one, since from $s=2$ onward every increment is a multiple of $p^4$. In particular the table in Theorem 1 of \cite{PG08} gives the first three digits of all six limiting total masses.

\section{The extra precision for Franel numbers after summing the masses}
We shift the lower index in all three copies of the binomial coefficient. For $0\le k\le n$ let
\[
 B(n,k;X)=\frac{n!}{\prod_{i=1}^k(i+X)\prod_{i=1}^{n-k}(i-X)},\quad
 S_n(X)=\sum_{k=0}^n B(n,k;X)^3.
\]
\begin{lem}\label{shift}
We have $[X^2]S_n(X)=12 W_{4,n}$ for every $n\ge0$.
\end{lem}
\begin{proof}
For $n\ge2$, $y=k+X$ and
\[
 P_n(y)=4y^3+(6-18n)y^2+(27n^2-15n)y+n^2(10-14n),
\]
set $G(k)=y^3P_n(y)B(n,k;X)^3/(n^3(n-1))$. The rule
\[
 B(n,k+1;X)=B(n,k;X)(n-y)/(y+1)
\]
extends the product beyond the last index. Expanding gives
\begin{align*}
 G(k+1)-G(k)={}&n^2B(n,k;X)^3-(7n(n-1)+2)B(n-1,k;X)^3\\
 &-8(n-1)^2 B(n-2,k;X)^3 .
\end{align*}
Indeed, the successive ratios on decreasing $n$ are $(n-y)/n$ and $(n-1-y)/(n-1)$. On summing from $0$ to $n$, both endpoints and the tails of the shorter rows vanish modulo $X^3$. The quadratic coefficient satisfies (1) and its two initial values are $0,12$.
\end{proof}

\textbf{Descent of the formal series.} Write $N=mp^s$ and $X=p^{s+\ell}Y$, $s\ge1$. We claim that
\[
 S_N(X)-S_{N/p}(X/p)\in p^{3s}\Zp[[Y]].\tag{7}
\]
All products $\prod_{i=1}^d(1\pm X/i)$ for $d\le N$ are units of $\Zp[[Y]]$. If $a=\min(s,\vp(k))$, each deformed binomial coefficient contributes at least $s-a$ by $\binom Nk=(N/k)\binom{N-1}{k-1}$ for $k>0$. Cubing covers $p\nmid k$.

When $p\mid k$, we compare with $B(N/p,k/p;X/p)$. For $a\ge1$, $p^a\mid d$ and $Z\in p^a\Zp[[Y]]$,
\[
 \prod_{\substack{1\le i\le d\\p\nmid i}}(1+Z/i)\equiv1\pmod{p^{3a}}.\tag{8}
\]
Indeed, the sum of inverse squares is zero modulo $p^a$ by considering complete blocks and multiplying by two. The sum of inverses is zero modulo $p^{2a}$ by pairing $i$ and $d-i$ and expanding through the linear term in $d$. This cancels the first two terms of the expansion in (8).

The ratio of the ordinary binomial coefficients is the product (8) with $d=k$, $Z=-N$, since for $k>0$ we have $\binom Nk=(-1)^{k-1}(N/k)\prod_{1\le i<k}(1-N/i)$. The signs cancel and $k$ is omitted from the product of units. For $k=0$ the ratio is one. The other two ratios of products correspond to $d=k,N-k$ and $Z=X,-X$. By (8) the ratio of the deformed binomial coefficients is one modulo $p^{3a}$. Cubing the lower term contributes a further $3(s-a)$ powers. This gives (7). The coefficient of $Y^2$ in the difference is $12p^{2\ell}(R_{4,s,m}-R_{4,s-1,m})$ by Lemma \ref{shift}. Since $p\nmid12$, this estimate completes the proof of Theorem \ref{main}.

\section{The defect associated with a fixed orbit}
Let $d$ be rational with $d\in\Zp$ and $\Delta=d(d-4)(d-36)\in\Zp^\times$. For the orbital parameters of \cite{PG01,PG02} this coordinate comes from a null trajectory in Reissner--Nordström spacetime. The arithmetic calculation also applies to all other rationals satisfying the stated unit condition. Only finite sums occur in what follows. Set $h=(p-1)/2$, $\epsilon=(\frac dp)$ and
\[
 F_r=\sum_{n=0}^{p-1}\binom{2n}n\frac{U_{r,n}}{(d-r)^n},\qquad
 T_r=\left(\frac{d(d-r)}p\right)F_r,\qquad
 \mathcal H=\sum_{n=0}^h\binom{2n}n U_{0,n}d^{h-n}.
\]
We restrict attention to the ordinary case $p\nmid\mathcal H$. Define
\[
 \mathcal C=8dT_0-9(d-4)T_4+(d-36)T_{36},\quad
 \widehat\xi=\frac{d(d-4)}{2F_0}\frac{T_4-T_0}{p},\quad
 D_{\rm real}=\frac{\mathcal C}{p^2F_0}.
\]
The results of \cite[\S\S{}11--14]{PG02} and \cite[\S{}2]{PG07} that we use as inputs are $T_r\equiv F_0\equiv\epsilon\mathcal H\bmod p$, the integrality of $D_{\rm real}$ and
\[
 D_{\rm real}\equiv \kappa_p+
 \frac{144}{\mathcal H}\sum_r\chi_r\sum_{m=1}^h
 \binom{2m}m(d-r)^{h-m}W_{r,m}+\frac{432\widehat\xi^2}{\Delta}\pmod p,
 \quad \kappa_p=4\sum_{j=1}^{\lfloor p/3\rfloor}j^{-2}.\tag{9}
\]
For the fixed orbit an exception means $p^3\mid\mathcal C$. In (9) we retain the displacement $\widehat\xi$ of the orbit from the vertex of the quadratic in \cite{PG02}. Varying $d$ within its residue class modulo $p$ can change this displacement.

\textbf{Convention.} We use the rational values of $\mathcal H$, $\widehat\xi$ and $\Delta$ given here at every height. This specifies a lift of the displacement term.

\section{Two contributions to the slope in the weight variable}
Let $\Lambda=\Zp[[T]]$, $u(j)=\log_p(j^{p-1})/\log_p(1+p)$ for $j\in\Zp^\times$, and $T_z=(1+p)^z-1$ for $z\in\Zp$. Thus $(1+T_z)^{u(j)}=(j^{p-1})^z$. For $s\ge0$ define
\[
 P_s(T)=144\sum_r\chi_r\sum_{m=1}^h\binom{2m}m(d-r)^{h-m}
 \int_{\Zp^\times}(1+T)^{u(j)}\,d\nu_{r,s,m}(j).
\]
Theorem \ref{measure} gives $P_\infty-P_s\in p^{2s+2}\Lambda$, since all the binomial coefficients of the integrand are $p$-adic integers.

For the boundary term we use the functional of \cite[Lemma 13.1 and Theorem 13.2]{iwa} on continuous \emph{even} functions. For $a\ge1$ and $q=p^a$ define
\[
 I(f)=\lim_{a\to\infty}\eta^{a-1}
 \left(\sum_{\substack{1\le j<q/3\\p\nmid j}}f(j)
 -\frac13\sum_{\substack{1\le j<q\\p\nmid j}}f(j)\right).
\]
For a function that factors through reduction modulo $q$, the expression in parentheses is multiplied by $\eta$ on passing from $q$ to $pq$. When $p\equiv2\bmod3$, we reflect the last block by $j\mapsto q-j$ and use evenness. This proves compatibility and yields the limit by uniform approximation.

Let $D_b(T)=4I(j^{-2}(1+T)^{u(j)})$. With $\omega_p$ denoting the Teichmüller character,
\begin{align*}
 D_b(T_z)&=18\eta(3^{p-1})^{-z} L_p(2-(p-1)z,\psi\omega_p^{-1})\\
 &\equiv 4\eta^{a-1}\sum_{\substack{1\le j<p^a/3\\p\nmid j}}
       j^{-2}(j^{p-1})^z\pmod{p^a}.
\end{align*}
We justify the normalization. For integers $z\ge1$ set $k=(p-1)z-2$. Faulhaber's formula and the reflection identity for $B_{k+1}$ give
\[
 \sum_{1\le j<p^a/3}j^k=-\eta^a\frac{B_{k+1}(1/3)}{k+1}+o(1)
\]
as $a\to\infty$, with the error tending to zero in the $p$-adic topology. Indeed, the endpoint at which we evaluate the polynomial is $1+(p^a-r)/3$, $r=1$ or $2$ according to $p^a\bmod3$. Removing the multiples of $p$ introduces $1-\eta p^k$ after normalization. The full sum tends to zero, and $B_{k+1,\psi}=2\cdot3^kB_{k+1}(1/3)$. Interpolation in $-k$ then gives the factor $2\eta\,3^{-k}=18\eta(3^{p-1})^{-z}$. Continuity extends the identity to all $z\in\Zp$. In the congruence, the sum over all units vanishes by multiplication by two, since $2^{-2}(2^{p-1})^z-1$ is a unit. The integrand preserves congruences modulo $p^a$. In particular $D_b(0)\equiv\kappa_p\bmod p$.

\begin{thm}\label{weight}
Define
\[
 D(T)=D_b(T)+P_\infty(T)/\mathcal H+432\widehat\xi^2/\Delta,\qquad
 E=[T]D(T)\bmod p.
\]
If $E\ne0$, an exception occurs for $d$ precisely when there exists $z_*\in\Zp$ with $D(T_{z_*})=0$. In this case the root is unique and
\[
 \vp(D(T_z))=1+\vp(z-z_*),\qquad z_*\equiv-D(0)/(pE)\pmod p.
\]
Replacing $P_\infty$ by $P_s$ preserves the root modulo $p^{2s+1}$.
\end{thm}
\begin{proof}
By (9) we have $D(0)\equiv D_{\rm real}\bmod p$. In particular $D(T_z)\equiv D(0)\bmod p$ for every $z$. If $p\mid D(0)$, the reduction of the series $D(pY)/p$ is affine with slope $E$, and the series has a unique root in $\Zp$ by Hensel's lemma. The logarithm shows that the map $z\mapsto T_z$ is a bijection from $\Zp$ onto $p\Zp$. The divided difference of $D$ on $p\Zp$ is $E$ modulo $p$. Since $\vp(T_z-T_w)=1+\vp(z-w)$, lifting one digit at a time proves the assertions, including the last one by the precision of $P_s$.
\end{proof}

\section{\texorpdfstring{Two calculations to precision $p^3$}{Two calculations to precision p³}}
We obtain the slope $E$ from height zero. For the particular part it suffices to weight the summand $j$ in (2) by $u(j)\equiv(j^{p-1}-1)/p\bmod p$ for $1\le j\le m\le h$. Let $E_b=[T]D_b\bmod p$ and let $\delta=(P_1(0)-P_0(0))/(p^2\mathcal H)\bmod p$. For every $z$,
\[
 D(T_z)\equiv D_b(T_z)+P_0(T_z)/\mathcal H+
             432\widehat\xi^2/\Delta+p^2\delta\pmod{p^3}.
\]
Indeed, $P_\infty-P_1$ is a multiple of $p^4$ and the nonconstant terms of $P_1-P_0$ evaluated at $T_z$ are multiples of $p^3$.

\begin{center}
\begin{tabular}{crrrrrrrr}\toprule
$d$&$p$&$E_b$&$E$&$\delta$&$D(0)$&$D_{\rm real}$&$z_0$&$z_1$\\\midrule
$-81/10$&13&3&5&4&1313&1976&11&10\\
$-16/5$&79&5&53&55&459148&139277&23&75\\\bottomrule
\end{tabular}
\end{center}
For each orbit the table gives both defects modulo $p^3$ and records the exceptional weight as $z_*=z_0+pz_1\bmod p^2$. Both slopes change when the companion solutions are included. In both cases the defects already differ modulo $p^2$. Equality (9) identifies only their first digit. The weights in the table depend on the convention of \S{}6 and the choice of $j^\circ$ in (6).

\textbf{Reproducibility.} Run \texttt{python certificados.py} with Python 3.9 or later. The program checks 315 differences of total masses using $(n!)^2W_{r,n}$, with $p=5,7,11,13$ and respective maximum heights $5,4,3,3$, subject to $1\le m<p$ and $mp^s\le15625$. It also performs 30 comparisons of mass vectors by residue class modulo $p^2$. The program evaluates (9), the boundary term in blocks and the roots in the table using integer arithmetic. The program \texttt{seis\_alturas.py} independently checks $2592$ scalar descents in all six rows up to index $3125$, including initial multipliers with more than one digit.

\textbf{Scope.} The descent of the homogeneous solution \cite{str}, the binomial deformations of \cite{log} and the boundary term of \cite{iwa} enter at different levels. Here Lemma \ref{transfer} controls the masses and Lemma \ref{shift} explains the extra precision for the Franel total mass. For a construction using modular symbols see \cite{PG21}. Whether a given rational number has infinitely many exceptional primes remains open.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935054}{10.5281/zenodo.25935054}. The archive README lists the scripts and gives the commands for reproducing the checks.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{zag} D. Zagier, \href{https://people.mpim-bonn.mpg.de/zagier/files/tex/AperylikeRecEqs/fulltext.pdf}{Integral solutions of Apéry-like recurrence equations}, \S{}6.
\bibitem{beu} F. Beukers, \href{https://arxiv.org/abs/2403.03301}{Supercongruences using modular forms}, \S{}8.7.
\bibitem{str} A. Straub, \href{https://arxiv.org/abs/2301.12248}{Gessel--Lucas congruences for sporadic sequences}, Theorem 1.1.
\bibitem{log} S. Pineda Montoya, \href{https://arxiv.org/abs/2612.16252}{Higher Gessel--Lucas congruences and logarithmic columns for the fifteen sporadic Apéry-like sequences}.
\bibitem{iwa} S. Pineda Montoya, \href{https://hexagonmath.org/pdf/2612.08744v1}{Fourth-order periods and exceptional Iwasawa branches in Apéry-like towers}, \S{}13.

\bibitem{PG01} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Rational fractions of an elliptic period in the deflection of light}. Research manuscript PG01.

\bibitem{PG02} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Exceptional Franel primes for a fixed gravitational orbit}. Research manuscript PG02.

\bibitem{PG07} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{The Franel critical polynomial and an extension of the Gauss--Manin connection}. Research manuscript PG07.

\bibitem{PG08} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{The Franel supercongruence and the second solutions of Zagier's recurrences}. Research manuscript PG08.

\bibitem{PG21} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Integral descent at the cusps and local valuations of weight-four twists}. Research manuscript PG21.

\end{thebibliography}
\endgroup
\end{document}